\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,booktabs,array,longtable}
\usepackage{tikz,pgfplots}
\usetikzlibrary{arrows.meta,positioning,calc}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Exact Joint Spectral Envelope of the Second-Largest Adjacency and Laplacian Eigenvalues},
 pdfsubject={Spectral graph theory},
 pdfkeywords={adjacency eigenvalues, Laplacian eigenvalues, extremal graphs}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{2+\sqrt3}
\newcommand{\TT}{\mathsf T}
\newcommand{\BB}{\mathsf B}
\newcommand{\CCfour}{\mathsf C_4}
\newcommand{\CCfive}{\mathsf C_5}
\newcommand{\PP}[1]{\mathsf P_{#1}}

\newcommand{\diag}{\operatorname{diag}}

\def\GlobalSteps{%
\addplot[black,line width=.46pt,no marks,unbounded coords=jump] coordinates{(0.0000000000,2.0000000000) (0.6180339887,2.0000000000) (nan,nan)
(0.6180339887,2.3111078175) (0.7653668647,2.3111078175) (nan,nan)
(0.7653668647,2.4280067317) (0.8349996181,2.4280067317) (nan,nan)
(0.8349996181,2.4826959550) (0.8740320489,2.4826959550) (nan,nan)
(0.8740320489,2.5134647774) (0.8985641860,2.5134647774) (nan,nan)
(0.8985641860,2.5329977728) (0.9152717301,2.5329977728) (nan,nan)
(0.9152717301,2.5464447670) (0.9273322249,2.5464447670) (nan,nan)
(0.9273322249,2.5562476755) (0.9364263849,2.5562476755) (nan,nan)
(0.9364263849,2.5637032376) (0.9435188241,2.5637032376) (nan,nan)
(0.9435188241,2.5695608443) (0.9491999191,2.5695608443) (nan,nan)
(0.9491999191,2.5742827087) (0.9538501225,2.5742827087) (nan,nan)
(0.9538501225,2.5781689864) (0.9577251535,2.5781689864) (nan,nan)
(0.9577251535,2.5814228945) (0.9610030078,2.5814228945) (nan,nan)
(0.9610030078,2.5841868366) (0.9638112824,2.5841868366) (nan,nan)
(0.9638112824,2.5865635246) (0.9662437709,2.5865635246) (nan,nan)
(0.9662437709,2.5886288838) (0.9683709267,2.5886288838) (nan,nan)
(0.9683709267,2.5904402381) (0.9702466778,2.5904402381) (nan,nan)
(0.9702466778,2.5920416702) (0.9719129909,2.5920416702) (nan,nan)
(1.0000000000,3.0000000000) (1.7320508076,3.0000000000) (nan,nan)
(1.7320508076,3.3398768866) (1.7860083063,3.3398768866) (nan,nan)
(1.7860083063,3.4142135624) (1.8055156431,3.4142135624) (nan,nan)
(1.8055156431,3.4837732141) (1.8182253733,3.4837732141) (nan,nan)
(1.8182253733,3.4848619529) (1.8839510375,3.4848619529) (nan,nan)
(1.8839510375,3.5554341222) (1.8991694695,3.5554341222) (nan,nan)
(1.8991694695,3.5709307657) (1.9040793265,3.5709307657) (nan,nan)
(1.9040793265,3.5848901876) (1.9068471836,3.5848901876) (nan,nan)
(1.9068471836,3.5955906738) (1.9298318329,3.5955906738) (nan,nan)
(1.9298318329,3.6180339887) (1.9321605016,3.6180339887) (nan,nan)
(1.9321605016,3.6211638870) (1.9361061041,3.6211638870) (nan,nan)
(1.9361061041,3.6271977480) (1.9381298376,3.6271977480) (nan,nan)
(1.9381298376,3.6323324155) (1.9392218929,3.6323324155) (nan,nan)
(1.9392218929,3.6373321618) (1.9397226217,3.6373321618) (nan,nan)
(1.9397226217,3.6387785011) (1.9502111731,3.6387785011) (nan,nan)
(1.9502111731,3.6468666734) (1.9510319939,3.6468666734) (nan,nan)
(1.9510319939,3.6516147740) (1.9535353095,3.6516147740) (nan,nan)
(1.9535353095,3.6547564389) (1.9546137820,3.6547564389) (nan,nan)
(1.9546137820,3.6573385430) (1.9551839900,3.6573385430) (nan,nan)
(1.9551839900,3.6603078354) (1.9552327739,3.6603078354) (nan,nan)
(1.9552327739,3.6613706475) (1.9615254026,3.6613706475) (nan,nan)
(1.9615254026,3.6660315012) (1.9618986097,3.6660315012) (nan,nan)
(1.9618986097,3.6690296641) (1.9635653108,3.6690296641) (nan,nan)
(1.9635653108,3.6709436695) (1.9642302702,3.6709436695) (nan,nan)
(1.9642302702,3.6724821995) (1.9645777226,3.6724821995) (nan,nan)
(1.9645777226,3.6751965987) (1.9648036624,3.6751965987) (nan,nan)
(1.9648036624,3.6751989930) (1.9686829739,3.6751989930) (nan,nan)
(1.9686829739,3.6782175665) (1.9688818283,3.6782175665) (nan,nan)
(1.9688818283,3.6802729820) (1.9700573882,3.6802729820) (nan,nan)
(1.9700573882,3.6815578619) (1.9705069799,3.6815578619) (nan,nan)
(1.9705069799,3.6825750837) (1.9707401009,3.6825750837) (nan,nan)
(1.9707401009,3.6842975394) (1.9708895831,3.6842975394) (nan,nan)
(1.9708895831,3.6845185591) (1.9736080010,3.6845185591) (nan,nan)
(1.9736080010,3.6866289483) (1.9737258949,3.6866289483) (nan,nan)
(1.9737258949,3.6881226942) (1.9745952304,3.6881226942) (nan,nan)
(1.9745952304,3.6890436883) (1.9749190113,3.6890436883) (nan,nan)
(1.9749190113,3.6897648355) (1.9750859928,3.6897648355) (nan,nan)
(1.9750859928,3.6909495454) (1.9751920119,3.6909495454) (nan,nan)
(1.9751920119,3.6912201743) (1.9772002314,3.6912201743) (nan,nan)
(1.9772002314,3.6927771907) (1.9772756710,3.6927771907) (nan,nan)
(1.9772756710,3.6939105795) (1.9779430174,3.6939105795) (nan,nan)
(1.9779430174,3.6946026315) (1.9781871161,3.6946026315) (nan,nan)
(1.9781871161,3.6951400203) (1.9783125004,3.6951400203) (nan,nan)
(1.9783125004,3.6960027551) (1.9783915271,3.6960027551) (nan,nan)
(1.9783915271,3.6962690506) (1.9799346146,3.6962690506) (nan,nan)
(1.9799346146,3.6974644933) (1.9799857260,3.6974644933) (nan,nan)
(1.9799857260,3.6983533397) (1.9805134437,3.6983533397) (nan,nan)
(1.9805134437,3.6988921694) (1.9807039615,3.6988921694) (nan,nan)
(1.9807039615,3.6993078645) (1.9808015216,3.6993078645) (nan,nan)
(1.9808015216,3.6999633064) (1.9808626646,3.6999633064) (nan,nan)
(1.9808626646,3.7002085569) (1.9820849305,3.7002085569) (nan,nan)};
\addplot[black,only marks,mark=o,mark size=.76pt] coordinates{(0.0000000000,2.0000000000) (0.6180339887,2.3111078175) (0.7653668647,2.4280067317) (0.8349996181,2.4826959550) (0.8740320489,2.5134647774) (0.8985641860,2.5329977728) (0.9152717301,2.5464447670) (0.9273322249,2.5562476755) (0.9364263849,2.5637032376) (0.9435188241,2.5695608443) (0.9491999191,2.5742827087) (0.9538501225,2.5781689864) (0.9577251535,2.5814228945) (0.9610030078,2.5841868366) (0.9638112824,2.5865635246) (0.9662437709,2.5886288838) (0.9683709267,2.5904402381) (0.9702466778,2.5920416702) (1.0000000000,3.0000000000) (1.7320508076,3.3398768866) (1.7860083063,3.4142135624) (1.8055156431,3.4837732141) (1.8182253733,3.4848619529) (1.8839510375,3.5554341222) (1.8991694695,3.5709307657) (1.9040793265,3.5848901876) (1.9068471836,3.5955906738) (1.9298318329,3.6180339887) (1.9321605016,3.6211638870) (1.9361061041,3.6271977480) (1.9381298376,3.6323324155) (1.9392218929,3.6373321618) (1.9397226217,3.6387785011) (1.9502111731,3.6468666734) (1.9510319939,3.6516147740) (1.9535353095,3.6547564389) (1.9546137820,3.6573385430) (1.9551839900,3.6603078354) (1.9552327739,3.6613706475) (1.9615254026,3.6660315012) (1.9618986097,3.6690296641) (1.9635653108,3.6709436695) (1.9642302702,3.6724821995) (1.9645777226,3.6751965987) (1.9648036624,3.6751989930) (1.9686829739,3.6782175665) (1.9688818283,3.6802729820) (1.9700573882,3.6815578619) (1.9705069799,3.6825750837) (1.9707401009,3.6842975394) (1.9708895831,3.6845185591) (1.9736080010,3.6866289483) (1.9737258949,3.6881226942) (1.9745952304,3.6890436883) (1.9749190113,3.6897648355) (1.9750859928,3.6909495454) (1.9751920119,3.6912201743) (1.9772002314,3.6927771907) (1.9772756710,3.6939105795) (1.9779430174,3.6946026315) (1.9781871161,3.6951400203) (1.9783125004,3.6960027551) (1.9783915271,3.6962690506) (1.9799346146,3.6974644933) (1.9799857260,3.6983533397) (1.9805134437,3.6988921694) (1.9807039615,3.6993078645) (1.9808015216,3.6999633064) (1.9808626646,3.7002085569)};
\addplot[black,only marks,mark=*,mark size=.76pt] coordinates{(0.6180339887,2.0000000000) (0.7653668647,2.3111078175) (0.8349996181,2.4280067317) (0.8740320489,2.4826959550) (0.8985641860,2.5134647774) (0.9152717301,2.5329977728) (0.9273322249,2.5464447670) (0.9364263849,2.5562476755) (0.9435188241,2.5637032376) (0.9491999191,2.5695608443) (0.9538501225,2.5742827087) (0.9577251535,2.5781689864) (0.9610030078,2.5814228945) (0.9638112824,2.5841868366) (0.9662437709,2.5865635246) (0.9683709267,2.5886288838) (0.9702466778,2.5904402381) (0.9719129909,2.5920416702) (1.7320508076,3.0000000000) (1.7860083063,3.3398768866) (1.8055156431,3.4142135624) (1.8182253733,3.4837732141) (1.8839510375,3.4848619529) (1.8991694695,3.5554341222) (1.9040793265,3.5709307657) (1.9068471836,3.5848901876) (1.9298318329,3.5955906738) (1.9321605016,3.6180339887) (1.9361061041,3.6211638870) (1.9381298376,3.6271977480) (1.9392218929,3.6323324155) (1.9397226217,3.6373321618) (1.9502111731,3.6387785011) (1.9510319939,3.6468666734) (1.9535353095,3.6516147740) (1.9546137820,3.6547564389) (1.9551839900,3.6573385430) (1.9552327739,3.6603078354) (1.9615254026,3.6613706475) (1.9618986097,3.6660315012) (1.9635653108,3.6690296641) (1.9642302702,3.6709436695) (1.9645777226,3.6724821995) (1.9648036624,3.6751965987) (1.9686829739,3.6751989930) (1.9688818283,3.6782175665) (1.9700573882,3.6802729820) (1.9705069799,3.6815578619) (1.9707401009,3.6825750837) (1.9708895831,3.6842975394) (1.9736080010,3.6845185591) (1.9737258949,3.6866289483) (1.9745952304,3.6881226942) (1.9749190113,3.6890436883) (1.9750859928,3.6897648355) (1.9751920119,3.6909495454) (1.9772002314,3.6912201743) (1.9772756710,3.6927771907) (1.9779430174,3.6939105795) (1.9781871161,3.6946026315) (1.9783125004,3.6951400203) (1.9783915271,3.6960027551) (1.9799346146,3.6962690506) (1.9799857260,3.6974644933) (1.9805134437,3.6983533397) (1.9807039615,3.6988921694) (1.9808015216,3.6993078645) (1.9808626646,3.6999633064) (1.9820849305,3.7002085569)};
}
\def\LowSteps{%
\addplot[black,line width=.46pt,no marks,unbounded coords=jump] coordinates{(0.8349996181,2.4826959550) (0.8740320489,2.4826959550) (nan,nan)
(0.8740320489,2.5134647774) (0.8985641860,2.5134647774) (nan,nan)
(0.8985641860,2.5329977728) (0.9152717301,2.5329977728) (nan,nan)
(0.9152717301,2.5464447670) (0.9273322249,2.5464447670) (nan,nan)
(0.9273322249,2.5562476755) (0.9364263849,2.5562476755) (nan,nan)
(0.9364263849,2.5637032376) (0.9435188241,2.5637032376) (nan,nan)
(0.9435188241,2.5695608443) (0.9491999191,2.5695608443) (nan,nan)
(0.9491999191,2.5742827087) (0.9538501225,2.5742827087) (nan,nan)
(0.9538501225,2.5781689864) (0.9577251535,2.5781689864) (nan,nan)
(0.9577251535,2.5814228945) (0.9610030078,2.5814228945) (nan,nan)
(0.9610030078,2.5841868366) (0.9638112824,2.5841868366) (nan,nan)
(0.9638112824,2.5865635246) (0.9662437709,2.5865635246) (nan,nan)
(0.9662437709,2.5886288838) (0.9683709267,2.5886288838) (nan,nan)
(0.9683709267,2.5904402381) (0.9702466778,2.5904402381) (nan,nan)
(0.9702466778,2.5920416702) (0.9719129909,2.5920416702) (nan,nan)
(0.9719129909,2.5934676317) (0.9734030063,2.5934676317) (nan,nan)
(0.9734030063,2.5947454343) (0.9747432374,2.5947454343) (nan,nan)
(0.9747432374,2.5958970067) (0.9759551450,2.5958970067) (nan,nan)
(0.9759551450,2.5969401572) (0.9770562844,2.5969401572) (nan,nan)
(0.9770562844,2.5978894975) (0.9780611532,2.5978894975) (nan,nan)
(0.9780611532,2.5987571283) (0.9789818288,2.5987571283) (nan,nan)};
\addplot[black,only marks,mark=o,mark size=.76pt] coordinates{(0.8349996181,2.4826959550) (0.8740320489,2.5134647774) (0.8985641860,2.5329977728) (0.9152717301,2.5464447670) (0.9273322249,2.5562476755) (0.9364263849,2.5637032376) (0.9435188241,2.5695608443) (0.9491999191,2.5742827087) (0.9538501225,2.5781689864) (0.9577251535,2.5814228945) (0.9610030078,2.5841868366) (0.9638112824,2.5865635246) (0.9662437709,2.5886288838) (0.9683709267,2.5904402381) (0.9702466778,2.5920416702) (0.9719129909,2.5934676317) (0.9734030063,2.5947454343) (0.9747432374,2.5958970067) (0.9759551450,2.5969401572) (0.9770562844,2.5978894975) (0.9780611532,2.5987571283)};
\addplot[black,only marks,mark=*,mark size=.76pt] coordinates{(0.8740320489,2.4826959550) (0.8985641860,2.5134647774) (0.9152717301,2.5329977728) (0.9273322249,2.5464447670) (0.9364263849,2.5562476755) (0.9435188241,2.5637032376) (0.9491999191,2.5695608443) (0.9538501225,2.5742827087) (0.9577251535,2.5781689864) (0.9610030078,2.5814228945) (0.9638112824,2.5841868366) (0.9662437709,2.5865635246) (0.9683709267,2.5886288838) (0.9702466778,2.5904402381) (0.9719129909,2.5920416702) (0.9734030063,2.5934676317) (0.9747432374,2.5947454343) (0.9759551450,2.5958970067) (0.9770562844,2.5969401572) (0.9780611532,2.5978894975) (0.9789818288,2.5987571283)};
}
\def\HighSteps{%
\addplot[black,line width=.46pt,no marks,unbounded coords=jump] coordinates{(1.9615254026,3.6660315012) (1.9618986097,3.6660315012) (nan,nan)
(1.9618986097,3.6690296641) (1.9635653108,3.6690296641) (nan,nan)
(1.9635653108,3.6709436695) (1.9642302702,3.6709436695) (nan,nan)
(1.9642302702,3.6724821995) (1.9645777226,3.6724821995) (nan,nan)
(1.9645777226,3.6751965987) (1.9648036624,3.6751965987) (nan,nan)
(1.9648036624,3.6751989930) (1.9686829739,3.6751989930) (nan,nan)
(1.9686829739,3.6782175665) (1.9688818283,3.6782175665) (nan,nan)
(1.9688818283,3.6802729820) (1.9700573882,3.6802729820) (nan,nan)
(1.9700573882,3.6815578619) (1.9705069799,3.6815578619) (nan,nan)
(1.9705069799,3.6825750837) (1.9707401009,3.6825750837) (nan,nan)
(1.9707401009,3.6842975394) (1.9708895831,3.6842975394) (nan,nan)
(1.9708895831,3.6845185591) (1.9736080010,3.6845185591) (nan,nan)
(1.9736080010,3.6866289483) (1.9737258949,3.6866289483) (nan,nan)
(1.9737258949,3.6881226942) (1.9745952304,3.6881226942) (nan,nan)
(1.9745952304,3.6890436883) (1.9749190113,3.6890436883) (nan,nan)
(1.9749190113,3.6897648355) (1.9750859928,3.6897648355) (nan,nan)
(1.9750859928,3.6909495454) (1.9751920119,3.6909495454) (nan,nan)
(1.9751920119,3.6912201743) (1.9772002314,3.6912201743) (nan,nan)
(1.9772002314,3.6927771907) (1.9772756710,3.6927771907) (nan,nan)
(1.9772756710,3.6939105795) (1.9779430174,3.6939105795) (nan,nan)
(1.9779430174,3.6946026315) (1.9781871161,3.6946026315) (nan,nan)
(1.9781871161,3.6951400203) (1.9783125004,3.6951400203) (nan,nan)
(1.9783125004,3.6960027551) (1.9783915271,3.6960027551) (nan,nan)
(1.9783915271,3.6962690506) (1.9799346146,3.6962690506) (nan,nan)
(1.9799346146,3.6974644933) (1.9799857260,3.6974644933) (nan,nan)
(1.9799857260,3.6983533397) (1.9805134437,3.6983533397) (nan,nan)
(1.9805134437,3.6988921694) (1.9807039615,3.6988921694) (nan,nan)
(1.9807039615,3.6993078645) (1.9808015216,3.6993078645) (nan,nan)
(1.9808015216,3.6999633064) (1.9808626646,3.6999633064) (nan,nan)
(1.9808626646,3.7002085569) (1.9820849305,3.7002085569) (nan,nan)};
\addplot[black,only marks,mark=o,mark size=.76pt] coordinates{(1.9615254026,3.6660315012) (1.9618986097,3.6690296641) (1.9635653108,3.6709436695) (1.9642302702,3.6724821995) (1.9645777226,3.6751965987) (1.9648036624,3.6751989930) (1.9686829739,3.6782175665) (1.9688818283,3.6802729820) (1.9700573882,3.6815578619) (1.9705069799,3.6825750837) (1.9707401009,3.6842975394) (1.9708895831,3.6845185591) (1.9736080010,3.6866289483) (1.9737258949,3.6881226942) (1.9745952304,3.6890436883) (1.9749190113,3.6897648355) (1.9750859928,3.6909495454) (1.9751920119,3.6912201743) (1.9772002314,3.6927771907) (1.9772756710,3.6939105795) (1.9779430174,3.6946026315) (1.9781871161,3.6951400203) (1.9783125004,3.6960027551) (1.9783915271,3.6962690506) (1.9799346146,3.6974644933) (1.9799857260,3.6983533397) (1.9805134437,3.6988921694) (1.9807039615,3.6993078645) (1.9808015216,3.6999633064) (1.9808626646,3.7002085569)};
\addplot[black,only marks,mark=*,mark size=.76pt] coordinates{(1.9618986097,3.6660315012) (1.9635653108,3.6690296641) (1.9642302702,3.6709436695) (1.9645777226,3.6724821995) (1.9648036624,3.6751965987) (1.9686829739,3.6751989930) (1.9688818283,3.6782175665) (1.9700573882,3.6802729820) (1.9705069799,3.6815578619) (1.9707401009,3.6825750837) (1.9708895831,3.6842975394) (1.9736080010,3.6845185591) (1.9737258949,3.6866289483) (1.9745952304,3.6881226942) (1.9749190113,3.6890436883) (1.9750859928,3.6897648355) (1.9751920119,3.6909495454) (1.9772002314,3.6912201743) (1.9772756710,3.6927771907) (1.9779430174,3.6939105795) (1.9781871161,3.6946026315) (1.9783125004,3.6951400203) (1.9783915271,3.6960027551) (1.9799346146,3.6962690506) (1.9799857260,3.6974644933) (1.9805134437,3.6983533397) (1.9807039615,3.6988921694) (1.9808015216,3.6993078645) (1.9808626646,3.6999633064) (1.9820849305,3.7002085569)};
}

\newcommand{\SpectralPlots}{%
\begin{figure}[!htbp]\centering
\begin{tikzpicture}
\begin{axis}[width=.91\linewidth,height=5.0cm,xlabel={$t$},ylabel={$F(t)$},
 xmin=-.04,xmax=2.04,ymin=.92,ymax=3.83,axis lines=left,
 tick label style={font=\footnotesize},label style={font=\small},
 xtick={0,1,1.73205,2},xticklabels={$0$,$1$,$\sqrt3$,$2$}]
\GlobalSteps
\addplot[black,only marks,mark=*,mark size=1pt] coordinates
 {(0,1) (1,2.618034) (2,3.732051)};
\end{axis}
\end{tikzpicture}
\caption{The global envelope. Filled endpoints are included and open endpoints excluded. Only finitely many steps are drawn below \(1\) and \(2\); the missing steps accumulate at the marked limits. Heights and coordinates in the plots are for display.}
\label{fig:global}
\end{figure}
\begin{figure}[p]\centering
\begin{tikzpicture}
\begin{axis}[width=.87\linewidth,height=4.65cm,xlabel={$t$},ylabel={$F(t)$},
 xmin=.84,xmax=1.008,ymin=2.40,ymax=2.633,axis lines=left,
 tick label style={font=\footnotesize},label style={font=\small},
 xtick={.85,.9,.95,1},scaled ticks=false]
\LowSteps
\addplot[black,only marks,mark=*,mark size=1pt] coordinates {(1,2.618034)};
\end{axis}
\end{tikzpicture}\par\medskip
\begin{tikzpicture}
\begin{axis}[width=.87\linewidth,height=4.65cm,xlabel={$t$},ylabel={$F(t)$},
 xmin=1.9608,xmax=1.983,ymin=3.656,ymax=3.708,axis lines=left,
 tick label style={font=\footnotesize},label style={font=\small},
 xtick={1.962,1.968,1.974,1.980},scaled ticks=false,
 xticklabels={$1.962$,$1.968$,$1.974$,$1.980$}]
\HighSteps
\end{axis}
\end{tikzpicture}
\caption{Local views of the double-star levels \(4\le r\le24\) and the high-spectrum blocks \(4\le k\le8\), with the high panel clipped at the visible right boundary. Both staircases continue beyond the displayed steps.}
\label{fig:zooms}
\end{figure}
}

\tikzset{gvertex/.style={circle,fill=black,inner sep=1.25pt},
 ghub/.style={rectangle,draw,fill=white,inner sep=1.6pt}}
\newcommand{\V}[1]{\node[gvertex] at #1 {};}
\newcommand{\PathShape}[1]{%
 \draw (0,0)--({#1*.63},0);
 \foreach \j in {1,...,#1}{\V{({\j*.63},0)}}}
\expandafter\def\csname Shapep1\endcsname{\PathShape{1}}
\expandafter\def\csname Shapep2\endcsname{\PathShape{2}}
\expandafter\def\csname Shapep3\endcsname{\PathShape{3}}
\expandafter\def\csname Shapep4\endcsname{\PathShape{4}}
\expandafter\def\csname Shapep5\endcsname{\PathShape{5}}

\expandafter\def\csname Shapec4\endcsname{%
 \draw (0,0)--(.55,.37)--(1.18,0)--(.55,-.37)--cycle;
 \V{(.55,.37)}\V{(1.18,0)}\V{(.55,-.37)}}
\expandafter\def\csname Shapec5\endcsname{%
 \draw (0,0)--(.5,.43)--(1.14,.30)--(1.14,-.30)--(.5,-.43)--cycle;
 \V{(.5,.43)}\V{(1.14,.30)}\V{(1.14,-.30)}\V{(.5,-.43)}}

\newcommand{\HubPic}[2][.67]{%
 \begin{tikzpicture}[scale=#1,baseline=(current bounding box.center)]
 \foreach \angle/\branch in {#2}{\begin{scope}[rotate=\angle]\csname Shape\branch\endcsname\end{scope}}
 \node[ghub] at (0,0) {};
 \end{tikzpicture}}
\newcommand{\OneBranch}[2]{\shortstack{\strut\HubPic[.79]{0/#1}\\[.4ex]\strut#2}}
\newcommand{\NamedGraph}[2]{\shortstack{\strut\HubPic{#1}\\[.7ex]\strut#2}}
\newcommand{\GraphFigures}{%
\begin{figure}[p]\centering
\begin{tabular}{@{}cccc@{}}
\OneBranch{p1}{\(\PP{1}\)} & \OneBranch{p2}{\(\PP{2}\)} &
\OneBranch{p3}{\(\PP{3}\)} & \OneBranch{p4}{\(\PP{4}\)}\\[1.2ex]
\OneBranch{p5}{\(\PP{5}\)} & \OneBranch{t}{\(\TT\)} &
\OneBranch{c4}{\(\CCfour\)} & \OneBranch{c5}{\(\CCfive\)}
\end{tabular}\par\medskip
\begin{tabular}{@{}ccc@{}}
\OneBranch{center}{center-marked \(P_3\)} &
\OneBranch{endpair}{both-end-marked \(P_5\)} &
\OneBranch{b}{\(\BB\)}
\end{tabular}
\caption{The eight subcritical branches (first two rows) and the three critical branches (bottom row). The square is the common external hub and is omitted from the grounded matrix.}
\label{fig:branches}
\end{figure}

\begin{figure}[p]\centering
\begin{tikzpicture}[scale=.85,baseline=(current bounding box.center)]
\V{(0,0)}\V{(1,0)}\draw(0,0)--(1,0);
\foreach \v in {-.65,0,.65}{
 \draw (0,0)--(-.9,\v) (1,0)--(1.9,\v);
 \V{(-.9,\v)}\V{(1.9,\v)}
}
\node[below] at (.5,-.68) {\(S(r,s)\)};
\node[below,scale=.8] at (-.9,-.93) {\(r\) leaves};
\node[below,scale=.8] at (1.9,-.93) {\(s\) leaves};
\end{tikzpicture}
\qquad
\begin{tikzpicture}[scale=.84,baseline=(current bounding box.center)]
\draw (0,0) circle[radius=.46] (2,0) circle[radius=.46];
\node at (0,0) {\(K_r\)};\node at (2,0) {\(K_r\)};
\draw (.46,0)--(1.54,0);\V{(.46,0)}\V{(1.54,0)}
\node[below] at (1,-.68) {\(B(r,r)\)};
\end{tikzpicture}\par\bigskip
\NamedGraph{0/b,120/t,240/p1}{\(H\)}
\qquad\NamedGraph{0/b,120/t,240/p2}{\(J\)}
\qquad\NamedGraph{0/b,120/t,240/p3}{\(K\)}
\caption{General double-star and barbell constructions (top), and the first three high-spectrum minimizers (bottom). The three leaves on each side of the double star illustrate the two free multiplicities.}
\label{fig:early}
\end{figure}

\begin{figure}[p]\centering
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Triangle branches at the hub & Extra branch\\
\midrule
\(G_k\) & \(k+1\) & none\\
\(G_{k-1}+\CCfive\) & \(k\) & \(\CCfive\)\\
\(G_k+\PP{j}\) (\(j=1,2,3,4\)) & \(k+1\) & \(\PP{j}\)\\
\(G_{k+1}\) & \(k+2\) & none\\
\bottomrule
\end{tabular}\par\medskip
\NamedGraph{0/b,85/t,157/t,239/c5,300/p2}{\(G_1+\CCfive+\PP{2}\)}
\qquad
\NamedGraph{0/b,64/t,126/t,184/t,249/c5,310/p2}{\(G_2+\CCfive+\PP{2}\)}\par\bigskip
\NamedGraph{0/b,105/t,235/t}{\(G_j:\ (j+1)\TT\)}
\qquad
\NamedGraph{0/b,92/t,170/p1,250/p1}{\(T_j:\ j\TT+2\PP{1}\)}
\caption{One \(\BB\) is common to every periodic-stage construction. The middle row shows the two special transition graphs with all branches. The last row compares the tied constructions schematically; the displayed multiplicities give their exact parameter dependence.}
\label{fig:periodic}
\end{figure}

\begin{figure}[p]\centering
\NamedGraph{0/p2,100/p2,225/p1}{\(t=1:\ \ge2\) two-edge arms, any leaves}
\qquad
\NamedGraph{0/b,150/b,262/p2}{\(t=2:\ \ge2\) copies of \(\BB\)}
\caption{Endpoint families. At \(t=2\) any further branches from Figure~\ref{fig:branches} are allowed. The drawings show examples and the labels specify all multiplicities.}
\label{fig:endpoints}
\end{figure}
}

\allowdisplaybreaks[2]
\title[The Exact Joint Spectral Envelope]{The Exact Joint Spectral Envelope of the Second-Largest Adjacency and Laplacian Eigenvalues}
\author{Qirui Zhu}
\address{Qirui Zhu, Independent Researcher}
\email{2025214823@mail.hfut.edu.cn}
\urladdr{https://orcid.org/0009-0002-9611-2834}
\author{Jiayuan Wang}
\address{Jiayuan Wang (corresponding author), Independent Researcher}
\email{momentumofdreams@gmail.com}
\urladdr{https://orcid.org/0009-0006-6038-9961}
\thanks{Corresponding author: Jiayuan Wang.}
\hypersetup{pdfauthor={Qirui Zhu and Jiayuan Wang}}

\begin{document}
\begin{abstract}
For finite simple connected graphs on at least two vertices, write
\(\lambda_2\) and \(\mu_2\) for the second-largest adjacency and ordinary
Laplacian eigenvalues. We determine
\(F(t)=\inf\{\mu_2(G):\lambda_2(G)\ge t\}\) for all \(0\le t\le2\) and
classify every minimizer. A double-star staircase accumulates at \(1\).
Above \(\sqrt3\) there are twenty transition levels followed by an
infinite sequence of six-level blocks beginning at the smallest possible
index \(4\). The proof combines a sharp maximum-degree reduction,
explicit Schur-complement comparisons valid on algebraic intervals,
and finite certificates based on exact characteristic-polynomial root
counts. We also obtain the optimal coefficient \(8/\sqrt3\) in a
quadratic lower bound and the exact gap for nonstars in Cazenave's
inequality.
\end{abstract}
\maketitle
\raggedbottom
\section{Introduction}\label{sec:introduction}

The second-largest adjacency and Laplacian eigenvalues describe different
features of a graph. A pointwise inequality between the two values gives a
constraint on the feasible pairs. Computing the lower boundary under an
adjacency threshold also asks which graphs first attain each Laplacian
value, which graphs share a value, and how the boundary behaves near a
spectral limit.

For connected simple graphs, Cazenave obtained the linear bound
\(\mu_2\ge\lambda_2+1\) and posed the quadratic bound
\(\mu_2^2\ge4\lambda_2+1\) \cite[Theorem~1 and Conjecture~6(ii)]{Cazenave2026}.
Kramer proved the quadratic inequality, characterized equality, and
identified a first nontrivial jump beyond \(\lambda_2(P_4)\)
\cite[Theorem~1 and Corollary~4]{Kramer2026}. The integer neighbor
counts in Cazenave's proof give the ceiling form used below.

Descriptions based on a single spectrum provide pertinent structural
information. Li, Guo and Shiu classified the connected graphs with
\(\mu_2\le3\) \cite{LiGuoShiu2013}. Wu, Yu and Shu treated a larger
threshold \cite{WuYuShu2014}. Chang and Lin classified the trees with
\(\mu_2\le2+\sqrt3\) and identified the trees attaining equality
\cite[Theorem~1.1 and Corollary~3.2]{ChangLin2025}. We use a separate
generation argument for the strict, bounded-degree subfamily and its
supergraphs since the adjacency threshold must also be enforced.
Grounded Laplacians are standard principal submatrices
\cite{PiraniSundaram2016}. The coupled and uncoupled modes of such
matrices are both needed for the present comparison. The limit at \(2\)
also has a connection to the use of small graph extensions in spectral
limit point problems \cite{Hoffman1972,Shearer1989}; here both coordinates
are second-largest eigenvalues and the order comes from joint
minimization.

Our main result describes the entire lower boundary up to adjacency
threshold \(2\). The two infinite ranges have different structure.
Below \(1\) a single increasing double-star parameter indexes the steps.
Near \(2\) the same six graph constructions recur at successive values
of a triangle-multiplicity parameter; periodicity refers to these
constructions, with strictly increasing spectral endpoints. The finite
transition and the equality analysis show where this recurrence begins.
The spectral inequalities in Section~\ref{sec:inequalities} are
consequences of this boundary and the signed-neighbor bound.

The proof uses exact finite computations where graph enumeration or
univariate sign certification is required. The unbounded quantifiers
are handled by a spanning-tree reduction, a sharp rooted structure
reduction, and a finite terminating set of comparisons that applies to
all multiplicities.


\section{Notation and main results}\label{sec:main}

Throughout, a graph is finite, simple, undirected and connected, with
\(n\ge2\), unless a subgraph or a matrix block is explicitly under
discussion. The eigenvalues of \(A(G)\) and \(L(G)=D(G)-A(G)\) are ordered
decreasingly with multiplicity. We abbreviate
\begin{gather*}
 a(X)=\lambda_2(X),\qquad b(X)=\mu_2(X),\\
 \beta=\frac{3+\sqrt5}{2},\qquad C=\CC,\qquad
 h_5=\frac{5+\sqrt5}{2}.
\end{gather*}
For \(t\in[0,2]\) set \(F(t)=\inf\{b(G):a(G)\ge t\}\).
A level represented by \(X\), after a representative \(Y\), means
\(F(t)=b(X)\) for \(a(Y)<t\le a(X)\). All assertions of uniqueness
refer to graph isomorphism.

Let \(S(r,s)\) be the double star whose adjacent centers have \(r\)
and \(s\) private leaves. Write \(B(r,r)\) for two disjoint \(K_r\)'s
joined by one bridge. A rooted branch consists of a connected graph
\(B\) and a nonempty marked subset of its vertices. Form a graph by
joining each marked vertex to a common hub outside the branches.
Use \(\PP{j}\) for an end-marked path on \(j\) vertices,
\(\TT\) for a path on two vertices marked at both ends, and
\(\BB\) for a triangle with one mark.
The names \(\CCfour,\CCfive\) denote both-end-marked paths on
three and four vertices, respectively. Their subscripts are their
cycle lengths after attaching the hub. Let \(G_k\), \(k\ge0\), have
one \(\BB\) and \(k+1\) branches of type \(\TT\). Thus \(G_0=B(3,3)\).
Addition of a named branch always refers to the same hub. Set
\(T_j=G_{j-1}+2\PP{1}\) for \(j\ge1\).

\begin{theorem}[Exact envelope and all minimizers]\label{thm:main}
The infimum defining \(F(t)\) is attained for every \(t\in[0,2]\).
Its values and minimizers are as follows.
\begin{center}
\small
\begin{tabular}{@{}lp{.69\linewidth}@{}}
\toprule
Threshold & Value and minimizers\\
\midrule
\(0\) & \(1\), attained by all stars of order at least three\\
\(0<t<1\) & \(b(S(r,1))\), uniquely, for
 \(r=\left\lceil t^2(2-t^2)/(1-t^2)\right\rceil\)\\
\(1\) & \(\beta\), a common hub with at least two two-edge arms and any leaves\\
\(1<t\le\sqrt3\) & \(3\), with the seven types and cutoffs of Section~\ref{sec:lower}\\
\(\sqrt3<t\le a(G_4)\) & the twenty levels of Section~\ref{sec:transition}\\
\(a(G_4)<t<2\) & the six-level blocks of Section~\ref{sec:period}\\
\(2\) & \(C\), with the branch family of Section~\ref{sec:endpoint}\\
\bottomrule
\end{tabular}
\end{center}
In the finite transition a representative is unique except at a level
ending at \(a(G_j)\), where \(T_j\) also attains the value up to
\(a(T_j)\). For each \(k\ge4\), the block on
\((a(G_k),a(G_{k+1})]\) has representatives in order
\[
 G_{k-1}+\CCfive,\quad G_k+\PP{1},\quad G_k+\PP{2},\quad
 G_k+\PP{3},\quad G_k+\PP{4},\quad G_{k+1}.
\]
The first five are unique. In the last level \(T_{k+1}\) also attains
the value up to \(a(T_{k+1})\). The smallest starting index for
this recurring order is \(4\).
\end{theorem}

The proofs below also yield the sharp structural threshold
\(\Delta\ge4\) when \(a(G)>\sqrt3\) and \(b(G)<C\), and the
best coefficient in \(\mu_2^2\ge c\lambda_2+1\) for all graphs.
We first record the matrix facts common to the arguments.

For a real symmetric matrix \(M\), let \(s_i(M)\) denote its \(i\)th
largest eigenvalue. We use Cauchy interlacing for principal
submatrices and Courant--Fischer for Rayleigh quotients
\cite{BrouwerHaemers2012}. In particular,
\(s_2(M-v)\le s_2(M)\le s_1(M-v)\) whenever the entries exist.
Adding an edge \(uv\) to a graph adds
\((e_u-e_v)(e_u-e_v)^{\mathsf T}\) to its Laplacian.
Padding a subgraph by isolates and applying the min--max principle
proves Laplacian eigenvalue monotonicity under subgraph inclusion
at any index of the smaller graph. For adjacency matrices
we use the corresponding monotonicity only for the largest eigenvalue,
by a nonnegative Perron vector.

\begin{lemma}[Rayleigh equality]\label{lem:eq}
Suppose \(H\) is a subgraph of \(G\) on the same vertex set after
padding by isolates. Suppose \(W\) is two-dimensional and
\(v^{\mathsf T}L(H)v=b\|v\|^2\) on \(W\). If \(\mu_2(G)=b\), there
is \(0\ne v\in W\) with \(L(G)v=bv\) and \(v_u=v_w\)
for every \(uw\in E(G)\setminus E(H)\).
\end{lemma}
\begin{proof}
Choose \(v\in W\) orthogonal to a top eigenvector of \(L(G)\).
Its Rayleigh quotient for \(L(G)\) is at most \(b\) and at least
its quotient for \(L(H)\), which is \(b\). Equality on the
orthogonal complement yields the eigenvector equation. The
difference of the two quadratic forms is a sum of edge squares.
\end{proof}

For a branch with indicator column \(c\), the block in the Laplacian
after deletion of the hub is \(D_B=L(B)+\diag(c)\). The coupling
column to the hub is \(-c\); the adjacency block instead has
coupling \(c\). Section~\ref{sec:branches} derives the scalar
Schur complements and locates the relevant roots.


\section{The lower spectral range}\label{sec:lower}

The spectral pairs of \(K_2\) and of a star of order at least
three are \((-1,0)\) and \((0,1)\), respectively. A connected
nonstar contains \(P_4\) or a triangle. Indeed a tree with no
\(P_4\) has diameter at most two, and a cycle is a triangle or
contains \(P_4\). Since \(b(P_4)=2\) and \(b(K_3)=3\), this proves
\(F(0)=1\) with exactly the asserted stars.

\begin{proposition}[Double-star levels]\label{prop:stars}
For \(0<t<1\), set
\[
r=\left\lceil\frac{t^2(2-t^2)}{1-t^2}\right\rceil .
\]
Then
\(F(t)=b(S(r,1))\), attained uniquely by \(S(r,1)\). The endpoints
are \(a_r=a(S(r,1))\), with \(a_0=0\), and the \(r\)th interval
is \((a_{r-1},a_r]\).
\end{proposition}
\begin{proof}
If \(b(G)<\beta\), then \(K_3\) and \(P_5\) are forbidden
because \(b(K_3)=3\), \(b(P_5)=\beta\). The only possible cycle
is \(C_4\). A chord makes a triangle and an external attachment
gives \(P_5\), so a graph containing a cycle has to be \(C_4\),
whose second adjacency value is zero. A tree with no \(P_5\)
is a star or a double star. A double star with at least two leaves
on both ends contains \(S(2,2)\), with \(b(S(2,2))=3\).
Thus with \(a(G)>0\) only the double stars \(S(r,1)\) remain.

Compress the \(r\) leaves on one center; the differences of
those leaves give zero in the adjacency matrix and \(1\) in
the Laplacian. The remaining quotient matrices, in the order
of first leaves, first center, second center, and last leaf, are
\begin{gather*}
 \begin{pmatrix}0&1&0&0\\ r&0&1&0\\0&1&0&1\\0&0&1&0\end{pmatrix},
 \\[.35em]
 \begin{pmatrix}1&-1&0&0\\-r&r+1&-1&0\\0&-1&2&-1\\0&0&-1&1\end{pmatrix}.
\end{gather*}
Consequently
\begin{gather*}
 a_r^2=\frac{r+2-\sqrt{r^2+4}}2,\qquad b_r=b(S(r,1)),\\
 p_r(x)=x^3-(r+5)x^2+(3r+7)x-r-3,
\end{gather*}
where \(b_r\) is the middle root of \(p_r\).
The smaller root of \(u^2-(r+2)u+r\) is positive, is strictly
increasing to \(1\) as \(r\to\infty\), and is at least \(t^2\)
exactly when \(r(1-t^2)\ge t^2(2-t^2)\). For example, its
strict increase follows from the expression
\(2r/(r+2+\sqrt{r^2+4})\).
Also \(p_r(0)<0\), \(p_r(1)=r\), \(p_r(2)=r-1\), and
\(p_r(\beta)=-1\). The two smaller roots lie in \((0,1)\)
and \([2,\beta)\), with \(b_1=2\).
Since \(p_{r+1}(x)-p_r(x)=-x^2+3x-1>0\) on \([2,\beta)\),
the middle roots strictly increase. Dividing their equation
by \(r\) gives \(b_r\to\beta\). The least eligible \(r\)
therefore gives the unique minimum.
\end{proof}

\begin{proposition}[The threshold \(1\)]\label{prop:one}
The value \(F(1)\) is \(\beta\). Its minimizers consist of
at least two two-edge arms and any number of leaves at one hub.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:stars} excludes \(b<\beta\) when
\(a\ge1\). Suppose \(b=\beta\) and \(a\ge1\).
If \(P_5\) were absent, the forbidden-subgraph argument in
that proposition would still apply and give \(a<1\).
Take a \(P_5\) with center \(u\). After deleting \(u\), its two
identical grounded arms have top eigenvalue \(\beta\),
with a nonzero coupling at \(u\). Their top eigenvectors,
padded by zeros, span a two-dimensional restriction at \(\beta\).
Lemma~\ref{lem:eq} gives an eigenvector with opposite coefficients
on the two arms by the equation at \(u\). On one grounded arm the
two entries have opposite signs and different absolute values,
by the matrix \(\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\).
The four nonzero coordinates are therefore distinct. No new edge
can touch them, except edges already in the initial \(P_5\).
Every other branch attaches through \(u\).

If another grounded block has an eigenvalue above \(\beta\),
restrict \(L-\beta I\) to that positive mode, one zero mode
from an original arm, and \(e_u\). Eliminate the positive mode
by a congruence. The remaining \(2\) by \(2\) block has a zero
diagonal entry for the arm and a nonzero off-diagonal coupling,
so its determinant is negative. There would be two positive
eigenvalues, a contradiction. Thus every other grounded block
has radius at most \(\beta\). An internal vertex of degree at
least two gives \(K_{1,2}\) as a subgraph, of Laplacian radius
\(3\). A both-marked two-vertex path also has grounded radius
\(3\). The only other options are single leaves and single-marked
two-vertex paths. Conversely, deleting the hub of any such
graph gives at least two adjacency blocks with top value \(1\)
and two grounded blocks with top value \(\beta\), and none
above the respective values. Interlacing gives the two
second eigenvalues exactly.
\end{proof}

\begin{lemma}[Signed-neighbor bound]\label{lem:signed}
If \(a(G)>0\), then \(b(G)\ge\lceil a(G)\rceil+1\).
\end{lemma}
\begin{proof}
A second adjacency eigenvector \(y\) has both signs, by
orthogonality to the positive Perron vector. At a maximal
positive entry, each same-sign neighbor contributes at most
that entry and other neighbors contribute nonpositively.
Thus there are at least \(\lceil a(G)\rceil\) same-sign
neighbors. Apply the same argument to \(-y\). The graph
contains two vertex-disjoint stars of this many leaves.
Their top Laplacian value is repeated in their disjoint union.
\end{proof}

\begin{proposition}[The six-vertex plateau]\label{prop:plateau}
For \(1<t\le\sqrt3\), \(F(t)=3\). The seven graph types in
Table~\ref{tab:plateau} are the minimizers, each on the interval
\((1,a(G)]\) for its own adjacency endpoint.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:signed} gives the lower bound and \(G_0\)
attains it even at \(\sqrt3\). For equality with \(a>1\),
use the two disjoint \(K_{1,2}\)'s provided by that lemma.
The two top Laplacian vectors of these stars are proportional
to \((2,-1,-1)\) on each star. Lemma~\ref{lem:eq} shows that
new edges cannot leave the support of the resulting vector.
By connectedness its support is the whole graph and hence
both full stars. There are exactly six vertices. The exact
certificate enumerates every same-order supergraph of the
two stars, retaining connected graphs with \(a>1\), \(b=3\),
and removes repetitions by testing all vertex permutations.
It gives Table~\ref{tab:plateau}. The last row is \(G_0\),
with \(a=\sqrt3\); the other rows have smaller endpoints.
\end{proof}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Edges added & Adjacency characteristic polynomial\\
\midrule
\(24,25\) & \(x^6-6x^4+6x^2\)\\
\(23\) & \(x^6-5x^4+5x^2\)\\
\(25\) & \(x^6-5x^4+6x^2-1\)\\
\(15,25,45\) & \(x^6-7x^4-2x^3+8x^2+4x\)\\
\(12,23\) & \(x^6-6x^4-2x^3+7x^2+4x\)\\
\(25,45\) & \(x^6-6x^4-2x^3+8x^2+4x-1\)\\
\(12,25,45\) & \(x^6-7x^4-4x^3+11x^2+12x+3\)\\
\bottomrule
\end{tabular}
\caption{The seven plateau types. Each graph also contains the four
edges \(01,02,34,35\). Its endpoint is the second-largest root of the
polynomial, with multiplicity.}
\label{tab:plateau}
\end{table}


\section{Structural reduction}\label{sec:structure}

For \(P_n\) the ordinary Laplacian eigenvalues are
\(2-2\cos(j\pi/n)\), \(0\le j<n\). In particular \(b(P_{12})=C\),
so \(b(G)<C\) forbids \(P_{12}\) as a subgraph.

\begin{proposition}[Local finiteness]\label{prop:finite}
Let \(c<C\). The graphs with \(a(G)>\sqrt3\) and \(b(G)\le c\) have
diameter at most \(10\) and maximum degree at most
\(D=\lfloor c+2/(C-c)\rfloor\). If such graphs exist, their order is at most
\(1+D\sum_{i=0}^9(D-1)^i\).
\end{proposition}
\begin{proof}
The forbidden path gives the diameter. Choose a maximum-degree
vertex \(u\). Interlacing for \(A(G-u)\) gives a component \(J\)
with adjacency spectral radius greater than \(\sqrt3\).
We construct a unit vector \(w\) supported on \(J\) with
\(w^{\mathsf T}L(G)w\ge C\) and both its positive-coordinate sum
and its negative-coordinate sum of absolute values at most \(\sqrt2\).

If \(J\) contains \(K_{1,3},C_4\), or \(P_6\), take the top
Laplacian mode of that subgraph and pad by zeros. The same-sign
sums squared are \(3/4\) for the star and \(1\) for the four-cycle.
For \(P_6\) the largest mode has opposite coordinates under
reversal, with three positive and three negative entries. Each sign
has squared norm \(1/2\), giving a bound \(3/2\). Its eigenvalue is
\(C\), and the star and four-cycle each have top eigenvalue \(4\).
Without these subgraphs \(J\) is a path on at most five vertices
or a triangle or five-cycle. Paths of this order have adjacency
spectral radius at most \(\sqrt3\), by
\(2\cos(\pi/(n+1))\). In a cycle choose a vertex joined to \(u\),
and label it \(0\). In a triangle use the normalized mode
proportional to \((1+\sqrt3,-1,-1)\) of its single-mark grounded
block at \(C\). In the five-cycle take
\(w=(2,-1,1,1,-1)/\sqrt8\) in cyclic order. The one-mark
quadratic form is \(15/4\), and the required squared sums are
\(2\) and \(1/2\).

On \(\operatorname{span}(e_u,w)\) the diagonal entries of
\(L(G)-cI\) are \(d(u)-c\) and at least \(C-c\).
The off-diagonal square is at most \(2\), since the entry is a
sum over the neighbors of \(u\) of the coordinates of \(w\),
up to sign. If \(d(u)>c+2/(C-c)\), this restriction is positive
definite, contradicting \(b(G)\le c\). The order bound follows
by counting vertices in successive layers about one vertex.
\end{proof}

\begin{lemma}\label{lem:deldegree}
If \(b(G)<C\) and \(d(u)\ge5\), then \(\Delta(G-u)\le2\).
\end{lemma}
\begin{proof}
If \(G-u\) contains a three-leaf star, let \(W\) be its four
vertices and \(v\) its center. If \(u\) has at most two neighbors in
\(W\), there are three outside \(W\) and hence two disjoint
three-leaf stars. If \(u\) has at least three neighbors in \(W\)
and is adjacent to \(v\), two common leaves and \(uv\) give
\(K_4-e\). Otherwise \(u\) is joined to all three leaves and at
least two outside vertices, giving \(K_{2,3}\) with two
additional leaves at one degree-three vertex. The first two
forbidden graphs have \(b=4\). The third has \(b>C\) by the
integer-matrix certificate in Section~\ref{sec:certification}.
\end{proof}

\begin{lemma}[Grounded branch census]\label{lem:census}
Among paths on \(1,\ldots,11\) vertices and cycles on \(3,\ldots,11\)
vertices, with a nonempty marked set, there are \(2450\) rooted
isomorphism types. Their grounded maximum eigenvalues are below,
equal to, or above \(C\) for \(8,3,2439\) types, respectively.
The eight subcritical branches are
\[
 \PP{1},\PP{2},\PP{3},\PP{4},\PP{5},\TT,\CCfour,\CCfive .
\]
The critical branches are the center-marked three-vertex path,
the both-end-marked five-vertex path, and \(\BB\).
Among these eleven only \(\BB\) has adjacency radius
greater than \(\sqrt3\).
\end{lemma}
\begin{proof}
The automorphisms of a path are identity and reversal, and those of
a cycle are its dihedral group. Thus enumeration of the nonempty
bit masks modulo these explicit actions gives precisely the possible
rooted types, including the one-vertex graph. For every orbit the
program evaluates the root counts of \(L(B)+\diag(c)\) at \(C\)
and of \(A(B)\) at \(\sqrt3\) as specified in
Section~\ref{sec:certification}. A zero at \(C\) is counted with its
exact multiplicity, which certifies the three critical cases.
\end{proof}

\begin{proposition}[Bounded maximum degree]\label{prop:bounded}
If \(\Delta(G)\le4\) and \(b(G)<C\), then \(n\le21\) and
\(a(G)<4657/2500\). If \(\Delta(G)\le2\) under the same spectral
condition, then \(a(G)\le\sqrt3\).
\end{proposition}
\begin{proof}
These restrictions hold for every spanning tree except the asserted
adjacency bound, which is tested on supergraphs. Build trees from
\(P_2\) by leaf additions subject to \(\Delta\le4\) and the strict
Laplacian threshold. Removing a leaf preserves both restrictions.
Every eligible tree has a predecessor; any isomorphism to an
enumerated predecessor carries the attachment vertex with it.
For isomorphism rejection, recursively encode the unordered child
subtrees at the tree center. With two centers use the unordered
pair of codes of the halves across the center edge. Equality of
codes is equivalent to isomorphism by recursion. There are \(198\)
surviving trees, one of order \(21\) and none of order \(22\).
Any larger eligible tree would have a \(22\)-vertex predecessor.

For each tree representative choose a fixed order of its nonedges.
The search adds edges in increasing index order and prunes as soon
as a degree exceeds \(4\) or \(b\ge C\). Every prefix of an eligible
supergraph satisfies both restrictions, by degree and Laplacian
monotonicity. Thus every admissible graph appears on at least one
tree representative, while appearances across representatives
can repeat. Exact counts on all \(2459\) surviving labeled
states certify \(a<4657/2500\). If \(\Delta\le2\), the graph is a
path or cycle of order at most \(11\). Their cosine adjacency
spectra yield \(a\le\sqrt3\).
\end{proof}

\begin{theorem}[Sharp joint structure]\label{thm:structure}
If \(a(G)>\sqrt3\), \(b(G)<C\), and \(\Delta(G)\ge4\), then
deleting any maximum-degree vertex gives one branch \(\BB\)
and a multiset of the eight subcritical branches.
The bound \(4\) is optimal.
\end{theorem}
\begin{proof}
First suppose \(d(u)=\Delta(G)\ge5\). Lemma~\ref{lem:deldegree}
and the forbidden \(P_{12}\) make every component eligible for
Lemma~\ref{lem:census}. Interlacing for \(A(G-u)\) gives an
active component, with adjacency spectral radius greater than
\(\sqrt3\). Its grounded block reaches or exceeds \(C\).
There is at most one such block, because two give \(b(G)\ge C\)
by interlacing. Other blocks must therefore be subcritical.

For a supercritical active component the principal matrix on \(u\)
and the component has the form
\[
 M_B(d)=
 \begin{pmatrix}d&-c^{\mathsf T}\\-c&D_B\end{pmatrix}.
\]
Increasing \(d\) adds a positive semidefinite diagonal term. For
\(s=8,7,6,5\) test \(M_B(\max(s,\one^{\mathsf T}c))\) against the
rational threshold \(37321/10000>C\). The count of failed
exclusions for all supercritical branches and for active branches
is shown below. A successful exclusion means the second largest
eigenvalue is strictly above the rational threshold.
\[
\begin{array}{c|rrrr}
 s&8&7&6&5\\ \hline
 \text{all failures}&0&1&4&13\\
 \text{active failures}&0&0&0&6
\end{array}
\]
The six active residual branches at \(d=5\), with all multisets of
subcritical branches of the remaining attachment degree, give \(307\)
rooted combinations. Direct exact spectral comparison excludes
all \(307\). The critical active branch is \(\BB\).

For maximum degree \(4\), use the complete finite population
in Proposition~\ref{prop:bounded}. Of the \(242\) labeled
states satisfying \(a>\sqrt3\), \(191\) have maximum degree
\(4\). For every one, the deletion of every maximum-degree
vertex gives the asserted components. This check examines the
components, attachment bits, and exact grounded eigenvalue
counts as in Lemma~\ref{lem:census}.
For sharpness, take a triangle on \(0,2,3\) and append
the path \(0,1,4,5,6,7,8\). The tested inequalities are
\(a>\sqrt3\), \(b<C\). The unique maximum-degree vertex \(0\)
has degree \(3\), and deletion of it leaves a path on two vertices
and a path on six. The certificate records the edge list and both
integer characteristic polynomials.
\end{proof}


\section{Rooted branches and exact spectral responses}\label{sec:branches}

For a branch \(B\) with indicator \(c\), set
\begin{align*}
 r_B(x)&=c^{\mathsf T}(xI-A_B)^{-1}c,\\
 \ell_B(x)&=c^{\mathsf T}(xI-D_B)^{-1}c,\qquad
 \psi_B(x)=\frac{\one^{\mathsf T}c+\ell_B(x)}{x}.
\end{align*}
For a fixed hub graph, the two scalar Schur complements are
\begin{align}
 S_A(x)&=x-\sum_B r_B(x),\notag\\
 S_L(x)&=x-d(u)-\sum_B\ell_B(x)=x\left(1-\sum_B\psi_B(x)\right).
 \tag{5.1}\label{eq:schur}
\end{align}
The sums include all branches with their multiplicities, and the
degree is \(d(u)=\sum_B\one^{\mathsf T}c\).

For a real symmetric block matrix \(M\) and a coupling column \(c\),
the resolvent response is
\(\sum_{\theta}\|\Pi_\theta c\|^2/(x-\theta)\), with \(\Pi_\theta\)
orthogonal projection onto the \(\theta\)-eigenspace. Discard zero
weights and collect repeated poles. The full matrix decomposes into
the hub coupled to one vector for each distinct pole, and the
orthogonal eigenspaces of the grounded block sum. Each open gap
between coupled poles and each exterior interval has exactly one
coupled root. Indeed the relevant Schur complement has derivative
\(1+\sum_{\theta}\|\Pi_\theta c\|^2/(x-\theta)^2>0\) and opposite
signs at the two ends of the interval. An uncoupled mode stays in
the full spectrum. For repeated poles the multiplicity lost by
collecting weights also supplies uncoupled eigenvectors.

Tables~\ref{tab:responses} and \ref{tab:hidden} give all responses
needed for the high branch family. They follow from a determinant
identity. For \(K=xI-M\),
\[
 \det K-\det(K-cc^{\mathsf T})=(\det K)c^{\mathsf T}K^{-1}c.
\]
Dividing the block characteristic polynomial by the monic
reduced denominator gives the factors from modes orthogonal to
the coupling. The extra two critical branches, which are used
only at \(t=2\), are included in Table~\ref{tab:critical}.
Their grounded maximum eigenvalue equals \(C\).

\begin{lemma}[Root comparison]\label{lem:rootcomp}
Consider a hub graph formed from one \(\BB\) and subcritical
branches. In the interval \((\sqrt3,2)\), the sign of \(S_A(x)\)
is negative, zero, or positive according as \(a(G)>x\), \(a(G)=x\),
or \(a(G)<x\). For \(x\in(181/50,C)\) above every grounded
eigenvalue of its subcritical branches, the same rule holds for
\(S_L(x)\) and \(b(G)\). In particular, if \(a(G)>\sqrt3\),
the second adjacency eigenvalue is the unique coupled root
in \((\sqrt3,2)\).
\end{lemma}
\begin{proof}
The adjacency block sum has exactly one eigenvalue greater than
\(x\in(\sqrt3,2)\) and no zero eigenvalue after shifting by \(x\).
It comes from \(\BB\) at \(2\). Under the stated conditions
the same holds for the Laplacian block sum, with its single
eigenvalue at \(C\) from \(\BB\). A symmetric congruence splits
\(xI-M\) into that shifted block sum and the scalar complement.
Its negative count is \(1\) plus the scalar negative count,
and its nullity is the scalar nullity. This proves the signs.
The top adjacency pole \(2\) is coupled, so the top full
eigenvalue is strictly bigger than \(2\), the next coupled
root is strictly below it, and no uncoupled mode is at \(2\).
Thus \(a(G)<2\). Using the analogous facts at \(C\) also
gives \(b(G)<C\) for this entire branch family.
\end{proof}

The \(\CCfive\) branch has a reversal-antisymmetric Laplacian
factor \(x^2-5x+5\). Its larger root is \(h_5\), which lies
above the coupled root for one of the graphs in the finite
transition. For \(\PP{5}\), the largest grounded eigenvalue
\(\rho_5\) belongs to the reduced denominator and lies in
\((3.68,3.683)\). All other subcritical grounded eigenvalues
are below \(181/50=3.62\). If \(\PP{5}\) occurs, the second
coupled root for \(L\) lies strictly between \(\rho_5\) and \(C\).
Every uncoupled mode, including duplicates at \(\rho_5\),
lies at or below \(\rho_5\). In this case \(b(G)>\rho_5\).

\begin{proposition}\label{prop:gk}
The characteristic polynomials of \(G_k\) are
\begin{align*}
p_{A,k}(x)&=(x-1)^k(x+1)^{k+2} Q_k(x),\\
Q_k(x)&=x^4-2x^3-(2k+4)x^2+(2k+6)x+4k+3,\\
p_{L,k}(x)&=x(x-3)^{k+2}(x-1)^k R_k(x),\\
R_k(x)&=x^3-(2k+8)x^2+(8k+17)x-2k-6 .
\end{align*}
The two second eigenvalues increase strictly to \(2\) and \(C\),
respectively, and \(a(G_0)=\sqrt3,\ b(G_0)=3\).
\end{proposition}
\begin{proof}
For the coupled part, split vertices into the hub, the bridge
vertex at the other end, the latter's two other triangle vertices,
and all non-hub vertices of the hub triangles. Compression to
constant coordinates on these four cells yields the displayed
factors \(Q_k\) and \(xR_k\); the zero-sum directions within
the cells give the other factors. Equivalently one may multiply
the Schur complement in \eqref{eq:schur} by all grounded
block determinants. The values for \(k=0\) follow by factoring
the two polynomials. Now \(Q_k(\sqrt3)>0\) for \(k>0\), while
\(Q_k(2)=-1\). Also \(R_k(3)=4k>0\) for \(k>0\), and
\(R_k(C)=-2\). Thus for \(k\ge1\) the second eigenvalues lie
strictly between the base values and the respective top poles,
by the coupled-root rule. Adding a \(\TT\) decreases each
complement strictly at the old second root. Its responses are
positive in those intervals. This gives strict increase.
At any fixed point sufficiently close to the top pole from
below, adding more copies of \(\TT\) makes the complement
tend to \(-\infty\); hence the limits are the top poles.
\end{proof}


\section{The finite transition}\label{sec:transition}

Fix \(q=3661371/10^6\). Full-matrix root counts give
\(b(G_4)<q<C\). Every graph with \(a(G)>\sqrt3\) and \(b(G)\le q\)
is in the rooted family of Theorem~\ref{thm:structure} or in
the bounded-degree population of Proposition~\ref{prop:bounded}.
We independently include all graphs from that population that
meet the two spectral thresholds.

In the rooted family, \(\PP{5}\) is excluded by interlacing:
its grounded top eigenvalue exceeds \(q\), so along with the
grounded eigenvalue \(C\) in \(\BB\) it would give \(b(G)>q\).
All other subcritical blocks are strictly below \(q\).
By Lemma~\ref{lem:rootcomp}, \(b(G)\le q\) is equivalent to
the rational budget
\begin{equation}
 \sum_{B\ne\BB}\psi_B(q)\ \le\ 1-\psi_{\BB}(q).
 \label{eq:budget}
\end{equation}
Every cost in the sum is positive. Enumerating the multiplicity
of each of the seven allowable branch types from zero up to the
integer part of the remaining budget divided by its cost gives
all nonnegative solutions without repetition. There are \(795\).
An exact check shows that all \(795\) have \(b(G)\le b(G_4)\),
\(773\) of them have \(a(G)>\sqrt3\), and \(570\) have
\(a(G)>a(G_1)\). This distinction between the budget
population and joint-threshold populations is used below.

\begin{theorem}[Twenty transition levels]\label{thm:transition}
On \((\sqrt3,a(G_4)]\) the ordered representatives are the
four rows below, read from left to right and top to bottom.
\begin{center}
\small
\begin{tabular}{@{}cl@{}}
\toprule
Levels & Representatives in order\\
\midrule
1--4 & \(G_0+\PP{1},\ G_0+\PP{2},\ G_0+\PP{3},\ G_1\)\\
5--8 & \(G_1+\PP{1},\ G_1+\PP{2},\ G_1+\PP{3},\ G_2\)\\
9--14 & \(G_1+\CCfive,\ G_2+\PP{1},\ G_2+\PP{2},\ G_2+\PP{3},
  \ G_1+\CCfive+\PP{2},\ G_3\)\\
15--20 & \(G_2+\CCfive,\ G_3+\PP{1},\ G_3+\PP{2},\ G_3+\PP{3},
  \ G_2+\CCfive+\PP{2},\ G_4\)\\
\bottomrule
\end{tabular}
\end{center}
The adjacency and Laplacian second eigenvalues each increase
strictly along the displayed list. At the level represented by
\(G_j\) for \(1\le j\le4\), \(T_j\) also attains the same value for
\(t\) up to its adjacency endpoint \(a(T_j)\), strictly between
the level's two endpoints. These are the only extra minimizers.
The first three representatives are also denoted \(H,J,K\)
in order. No graph with \(b(G)\le b(G_4)\) has \(a(G)>a(G_4)\).
\end{theorem}
\begin{proof}
For each qualifying multiset, build the full integer matrices
and isolate their second-largest roots. Sort by exact \(b\), grouping
equal second Laplacian roots by interval isolation and polynomial
gcd. In each group keep every graph whose \(a\) is greater than
the largest \(a\) in the strictly earlier groups. A discarded graph
is feasible only where an earlier group supplies a strictly lower
objective value. In a retained group the same \(b\) is attained up to
the largest \(a\), and the other retained graphs have their own
adjacency endpoints. This procedure gives the displayed representatives
and four additional minimizers. It handles the hidden value
\(b(G_1+\CCfive)=h_5\) by using the full Laplacian.

For the remaining graphs the bounded-degree enumeration yields
\(156\) labeled candidates with \(a>\sqrt3\) and \(b\le q\) after
deduplicating identical labeled edge lists across tree representatives.
For each candidate the program finds the first displayed level
whose adjacency endpoint is at least the candidate's \(a\).
It checks that the candidate's \(b\) is at least the value
there. If equal, a degree-filtered exact bijection check identifies
the candidate with a minimizer already retained at that value.
No additional endpoint occurs. Graphs with \(b>q\) cannot lower any
displayed value. The algorithm and exact polynomial comparisons are
specified in Section~\ref{sec:certification}.
\end{proof}


\section{The infinite period-six staircase}\label{sec:period}

Write \(q_A=49/25\), \(q_L=181/50\), and \(q_*=367514/100000\).
Exact comparisons give \(a(G_4)>q_A\), \(b(G_4)>q_L\),
and \(q_L>h_5\). Consider \(G\) with \(a(G)>a(G_4)\) and
\(b(G)<C\). Theorems~\ref{thm:structure} and \ref{thm:transition}
and Proposition~\ref{prop:bounded} imply that \(G\) is in the
rooted family and \(b(G)>b(G_4)\).

\begin{lemma}[Dominance comparisons]\label{lem:rules}
In a hub graph with these spectral bounds, each replacement in
Table~\ref{tab:rules} increases \(a\) strictly. All decrease \(b\)
strictly except \(2\PP{1}\to\TT\), which preserves \(b\).
\end{lemma}
\begin{proof}
On \((q_A,2)\) the new total \(r\) minus the old total \(r\)
is strictly positive for every row, including all ten pairs in
the last row. On \((q_L,C)\) the old total \(\psi\) minus the
new one is strictly positive for the strict rules other than
\(\PP{5}\to\TT\), and is identically zero for \(2\PP{1}\to\TT\).
In the \(\PP{5}\) rule the sign is positive on \((\rho_5,C)\).
The response table and Appendix~\ref{sec:appendix} give the
precise sign tests. For example,
\begin{align*}
 \psi_{\CCfour}-2\psi_{\TT}
 &=\frac{-2(x^2-4x+1)}{(x-1)(x^2-4x+2)},\\
 \psi_{\CCfive}+\psi_{\PP{3}}-2\psi_{\TT}
 &=\frac{-(x-3)(x^2-4x+1)(x^2-x-1)}
 {(x-1)(x^2-3x+1)(x^3-5x^2+6x-1)}.
\end{align*}
In the \(\PP{5}\) rule the reduced numerator has constant
positive sign from \(3.68\) to \(C\). Its denominator divides
the product of the characteristic polynomials of \(D_{\PP{5}}\)
and \(D_{\TT}\), and is positive above \(\rho_5\).

Apply Lemma~\ref{lem:rootcomp} at the two \emph{old} second
eigenvalues. Every new adjacency branch has spectral radius
at most \(\sqrt3\). No new Laplacian branch has a grounded
eigenvalue above \(q_L\), so the old \(b\) is still a valid
comparison point. In particular, any \(\PP{5}\) already present
satisfies \(b>\rho_5\). Both inertia comparisons therefore give
the asserted eigenvalue inequalities. The new \(a\) is still
above \(a(G_4)\). By Theorem~\ref{thm:transition}, the new \(b\)
is above \(b(G_4)\) as well, so the same comparison is available
on the next step.
\end{proof}

\begin{theorem}[Period six and its smallest index]\label{thm:period}
For each integer \(k\ge4\), the representatives of \(F\) on
\((a(G_k),a(G_{k+1})]\) are exactly those in Theorem~\ref{thm:main}.
They are strictly ordered in both second eigenvalues. The asserted
order fails at \(k=3\). All minimizers are as in that theorem.
\end{theorem}
\begin{proof}
Every replacement strictly decreases the number of branches other
than \(\TT\). The process therefore reaches a terminal multiset,
which consists solely of \(\TT\)'s, or contains one additional
\(\PP{j}\) for \(1\le j\le4\) or one \(\CCfive\).
For at most four \(\TT\)'s and no extra branch or one \(\PP{j}\),
the adjacency value is below \(q_A\). With \(\CCfive\) the same
is true for at most three \(\TT\)'s. It suffices to test the
largest multiplicity in each of these cases at \(q_A\), since
adding a \(\TT\) strictly decreases the adjacency complement
there. Thus the terminal graphs in the range of interest are
exactly the listed forms, with starting indices as claimed.

For consecutive forms from \(G_k\) through \(G_{k+1}\), the
responses of the unchanged branches cancel. The new minus old
adjacency difference is positive on \((q_A,2)\) for each of the
six rows of Table~\ref{tab:ordered}. For the first five rows the
new minus old Laplacian difference is positive on \((q_L,C)\).
The last row is positive on \((q_*,C)\), and full-matrix root
counts give \(b(G_4+\PP{4})>q_*\). Since adding copies of
\(\TT\) gives a Laplacian supergraph after padding by isolates,
\(b(G_k+\PP{4})\ge b(G_4+\PP{4})\) for every \(k\ge4\).
Starting with \(G_4\), Lemma~\ref{lem:rootcomp} thus gives strict
ordering of the entire sequence in both coordinates. The rational
counts \(b(G_3+\PP{4})>3.662>b(G_4)\) show that index \(3\) fails.
Every \(t<2\) in the tail is covered, by Proposition~\ref{prop:gk}.
Replacing any graph with \(a\ge t\), \(b<C\) terminates at a listed
graph with adjacency value at least \(t\) and no larger objective.
The earliest listed graph with \(a\ge t\) gives the minimum.
Graphs with \(b\ge C\) have strictly larger objective.

For equality, no strict rule can occur along a replacement
chain from a minimizing graph, because it gives a feasible graph
with strictly lower \(b\). Every minimizer is therefore obtained
by inverse replacements \(\TT\mapsto 2\PP{1}\) of its terminal
representative. The sign tests in Table~\ref{tab:ties} show that
on the first five levels one inverse replacement takes the
adjacency value below the preceding endpoint. On the sixth level
one such replacement gives
\[
 a(G_k+\PP{4})<a(T_{k+1})<a(G_{k+1}),
\]
while two take it below the preceding endpoint. Further inverse
replacements decrease the adjacency response at the tested
endpoint, so they cannot recover feasibility. All of these
comparisons take place in \((q_A,2)\). The identity
\(\psi_{\TT}=2\psi_{\PP{1}}\) preserves the relevant Laplacian
root for \(T_{k+1}\), with no hidden mode at the comparison
point. This proves exactly the additional equality range claimed.
The argument also excludes coincidences of response values at
an individual algebraic point, because any graph outside the
weak-replacement possibilities admits a strict improvement
along its terminating chain.
\end{proof}


\section{The endpoint \(t=2\)}\label{sec:endpoint}

\begin{theorem}\label{thm:two}
\(F(2)=C\). A graph attains this value if and only if it is
formed at one hub from at least two copies of \(\BB\) and any
multiset of branches among the eleven types in Lemma~\ref{lem:census}.
Every such graph has \(a(G)=2\).
\end{theorem}
\begin{proof}
Suppose \(a(G)\ge2\). Use a second adjacency eigenvector \(y\)
with both signs. If some maximal positive entry has at least
three positive neighbors, choose a \(K_{1,3}\) on those four
positive vertices. Otherwise every maximal positive entry
has exactly two positive neighbors and the eigenvector
equation forces equality throughout at these maxima. In this
case \(a(G)=2\), all positive neighbors of a maximum are
maxima, and no maximum has a negative neighbor. The maximum
vertices thus induce a union of cycles. At least one vertex
of a cycle is adjacent to a zero vertex, by connectedness.
At that vertex choose a \(K_{1,3}\) whose leaves are its
two cycle neighbors and that zero neighbor. Apply the same
construction to \(-y\). The two stars are disjoint or share
a single zero leaf. In the disjoint case \(b(G)\ge4>C\).
In the common-leaf case use that leaf \(u\) as hub.
Deleting it leaves two center-marked \(P_3\)'s, both grounded
at \(C\). Interlacing gives \(b(G)\ge C\).

Suppose equality holds. Each selected star then came from a
cycle in its sign-maximal set. Use the top vector on each
center-marked \(P_3\), with center entry \(1\) and both leaf
entries \(-1/(C-1)\). Their span in the original shared-leaf
subgraph has a constant quadratic restriction at \(C\).
By Lemma~\ref{lem:eq} the coefficients are opposite and
nonzero, from the equation at \(u\). Among the six support
vertices, only the two leaves on the same side can have equal
coordinates. Those leaves each have a further neighbor in
their sign-maximal cycle. It must be the other leaf. Thus
the two chosen branches are single-marked triangles, and any
other vertex can connect to them only through \(u\).
If an additional grounded block had an eigenvalue \(>C\),
its positive mode, a coupled zero mode of a triangle and
\(e_u\) would give two positive eigenvalues of \(L-CI\)
by the three-dimensional congruence from
Proposition~\ref{prop:one}.

It remains to identify the additional blocks of radius at most
\(C\). An internal \(K_{1,3}\) would give radius at least \(4\)
by padding and adding a nonnegative diagonal. Hence the
components are paths and cycles. In a component of order at
least six choose a \(P_6\) subpath containing a marked vertex.
The Laplacian top mode of \(P_6\), at \(C\), has no zero
entry. Adding the diagonal mark strictly raises its
Rayleigh quotient. Such a component is impossible. The
finite census in Lemma~\ref{lem:census} gives exactly the
eleven stated types.

Conversely, for any hub graph in the statement, deleting the hub
leaves at least two critical grounded blocks and every grounded
eigenvalue is at most \(C\). Interlacing yields \(b=C\).
The adjacency spectral radii are at most \(2\), since the
blocks are paths or cycles; the two triangle blocks reach
\(2\). Interlacing gives \(a=2\).
\end{proof}


\section{Sharp spectral inequalities}\label{sec:inequalities}

\begin{theorem}\label{thm:sharp}
For every graph in the stated domain,
\[
 b(G)^2\ \ge\ \frac8{\sqrt3}a(G)+1.
\]
The coefficient \(8/\sqrt3\) is largest possible and equality
holds exactly for stars of order at least three and for \(G_0\).
For a nonstar,
\[
 b(G)^2-4a(G)-1\ \ge\ 5-2\sqrt5,
\]
with equality exactly for \(P_4\).
\end{theorem}
\begin{proof}
Put \(s=8/\sqrt3\). If \(a\le0\), separate \(K_2\) and the
other stars, which have the spectral pairs already given.
Every nonstar has \(b\ge2\). For \(0<a\le a_1\), use \(b\ge2\)
and \(a_1=(\sqrt5-1)/2\), which gives \(1+sa_1<4\).
In the next range \(a_1<a\le a_2\), use \(b\ge b_2>9/4\)
and \(a_2<4/5\). For \(a_2<a\le1\) use
\(b\ge b_3>121/50\). The two lower bounds on \(b_r\)
follow by evaluating \(p_2(9/4)\) and \(p_3(121/50)\)
positively in \((2,\beta)\), and \(a_2^2=2-\sqrt2\).
In both ranges these bounds give \(b^2>sa+1\).
For \(1<a\le\sqrt3\), \(b\ge3\), with equality in the
quadratic inequality possible only at \(G_0\) by
Proposition~\ref{prop:plateau}. For \(\sqrt3<a\le2\) the first
transition level already gives \(b>16/5\), and
\((16/5)^2>1+2s\). For \(a>2\), put \(k=\lceil a\rceil\ge3\);
then \(b^2\ge(k+1)^2>1+sk\) by Lemma~\ref{lem:signed}.
The \(G_0\) equality makes \(s\) sharp.

For the nonstar bound, the same intervals give explicit
lower bounds for \(b^2-4a-1\). At \(0<a\le a_1\) the gap is
at least \(3-4a_1=5-2\sqrt5\). Equality requires \(b=2\)
and \(a=a_1\), which forces the first double star \(P_4\).
The next two intervals give gaps greater than
\((9/4)^2-4(4/5)-1\) and \((121/50)^2-5\), respectively.
On \(1<a\le\sqrt3\) the lower bound is \(8-4\sqrt3\);
on \(\sqrt3<a\le2\) it is strictly larger than
\((16/5)^2-9\); and for \(a>2\) it is at least
\(k(k-2)\ge3\). The \(a\le0\) nonstar gap is at least \(3\).
All these bounds outside the first positive interval exceed
\(5-2\sqrt5\).
\end{proof}

For completeness, the signed-neighbor bound gives strictness
of \(b\ge a+1\) at noninteger \(a>0\). If \(a=k\) is a positive
integer and \(b=k+1\), the two signed stars and
Lemma~\ref{lem:eq} force their joint support to be the whole
graph. Each sign set has \(k+1\) vertices. Sum \(Ay=ky\) over
the positive set. Its internal contribution is at most \(k\)
times the sum of the positive entries, and its external
contribution is strictly negative by connectedness. This is
impossible. The nonpositive pairs above leave equality in
the linear bound only for stars, including \(K_2\).

\begin{proposition}\label{prop:gap}
Along \(B(r,r)\) with \(r\ge2\), the positive linear gap
\(b-a-1\) tends to zero.
\end{proposition}
\begin{proof}
Zero-sum directions on the non-bridge vertices of each clique
have adjacency value \(-1\) and Laplacian value \(r\).
On the four remaining classes, symmetry and antisymmetry
between the cliques give adjacency quotient blocks
\(\left(\begin{smallmatrix}r-2&1\\r-1&\pm1\end{smallmatrix}\right)\)
and Laplacian quotient blocks
\(\left(\begin{smallmatrix}1&-1\\-(r-1)&r\mp1\end{smallmatrix}\right)\),
with coordinates ordered as non-bridge then bridge in each
clique. The resulting second eigenvalues are
\[
 b=r,\qquad a=\frac{r-3+\sqrt{r^2+2r-3}}2.
\]
In particular \(b-a-1=2/(r+1+\sqrt{r^2+2r-3})\to0\).
\end{proof}


\section{Exact computational certification}\label{sec:certification}

The computations used in the proof take integer graph matrices,
rational shifts, or shifts in a real quadratic field as inputs.
They use no floating-point eigensolver. We describe the root-count
test and the independent recovery of the finite search populations.

\begin{lemma}[Shifted sign count]\label{lem:descartes}
If a real monic polynomial \(p\) has only real roots, the number
of roots strictly above \(q\), with multiplicity, equals the
number of sign variations of the nonzero coefficients of \(p(q+z)\).
The smallest nonzero exponent of \(z\) is the multiplicity at \(q\).
\end{lemma}
\begin{proof}
Remove the zero roots of \(p(q+z)\). If its degree is \(m\), Descartes'
rule applied to this polynomial and its reflection bounds the
positive and negative root counts by two variation counts.
The sum of the latter counts is at most \(m\). In fact between
successive nonzero coefficients the total contribution is at most
their difference in exponents. The root counts add to \(m\), so
both bounds are exact.
\end{proof}

For each symmetric integer matrix the verifier computes its
characteristic polynomial by Berkowitz's division-free algorithm
as implemented in SymPy. Horner shifting clears positive
denominators. A quadratic-field coefficient \(u+v\sqrt d\)
with opposite summand signs is compared using \(u^2\) and \(dv^2\).
Thus \(q=1,2,\sqrt3,3,\beta,h_5,C\) and all rational cutoffs in
the paper are tested without choosing tolerances. For a second
eigenvalue, a strict upper bound is equivalent to at most one
root at or above the threshold; a strict lower bound is equivalent
to at least two roots strictly above it.

To compare two second eigenvalues at unspecified algebraic points,
bisect a rational spectral bracket by the same count. Disjoint
isolating intervals decide the sign. For overlapping intervals,
ensure that each contains just one distinct root of the relevant
polynomial, then test the intersection for a root of their
exact polynomial gcd. If no root is shared, further bisection
separates the two distinct algebraic numbers. When bisection lands
on the second root itself, compare that rational point directly.

The root count is also used for the component and forbidden-graph
tests in Section~\ref{sec:structure}. The certificate
includes the strict degree-three counterexample and the
rooted shape counts for each maximum-degree class. The
program checks all translated graph labels on the six-vertex
plateau using the permutation action of \(S_6\); no isomorphism
heuristic is used. A tree is represented by its center code, and
the supergraph recursion and the branch budget use explicit
monotonicity and ordered extension. The graph-generation proofs
in Sections~\ref{sec:structure} and \ref{sec:transition}
fix the scope of every finite calculation.

For the sign calculations in Section~\ref{sec:period},
reduce each response difference to a rational function. Count
roots of its numerator and denominator in the specified open
interval by a Sturm sequence and test one rational sample.
At an endpoint, take the one-sided sign of each Sturm polynomial
from the lowest nonzero term in its exact shifted expansion.
This permits zeros at an omitted endpoint such as \(C\).
For the exceptional \(\PP{5}\) denominator, the grounded
characteristic-polynomial divisibility and \(\rho_5\) bound
supply the sign immediately above the pole. These interval
certificates are uniform in all branch multiplicities.

A second implementation from the research audit used rational
symmetric congruence and pivoted inertia on the finite matrices.
The supplied verifier instead recomputes the determinant
polynomials and all shifted signs. The paper and the verifier
give computer-assisted mathematics in the usual sense. The claim
does not involve verification by a proof-assistant kernel.


\section*{Code and data availability}
The verifier, exact reference certificate, execution log, and figure
data generator are available in the
\href{https://github.com/V0idream/0019-spectral-envelope-reproducibility/tree/0429292efb836eb0f712994c51bd97b99ef96cfa}{public companion archive at fixed commit \texttt{0429292}}.
The archive includes instructions and pinned dependencies for
regenerating the certificate. The Python code is MIT-licensed.
The original data and documentation are CC BY 4.0.


\section*{Use of artificial intelligence and contributions}
Gemini was used in the main exploratory phase for graph searches,
candidate extremizers, conjecture formation, and development of
arguments. ChatGPT supported research coordination, counterexample
search, and review. Codex independently reconstructed the finite
verification, audited and revised mathematical arguments, and
prepared this manuscript and its reproduction package.
The human contributors directed and organized the project and
are the parties responsible for decisions about the work and
its submission. The contributors report checking and understanding
parts of the work. They do not claim independent human verification
of every proof.


\appendix
\section{Response and sign certificates}\label{sec:appendix}

For the first table, \(\PP{j}\) joins the hub by one edge at
an end of the \(j\)-vertex path. The remaining marks are as
defined in Section~\ref{sec:main}. The \(x\) multiplying
\(\psi\) in \eqref{eq:schur} is positive on all comparison
intervals of Section~\ref{sec:period}.

\begin{table}[htbp]\centering\small
\renewcommand{\arraystretch}{1.9}
\begin{tabular}{@{}lll@{}}
\toprule
Branch & \(r_B(x)\) & \(\psi_B(x)\)\\
\midrule
\(\PP{1}\)& \(\dfrac{1}{x}\)& \(\dfrac{1}{x-1}\)\\
\(\PP{2}\)& \(\dfrac{x}{x^2-1}\)& \(\dfrac{x-2}{x^2-3x+1}\)\\
\(\PP{3}\)& \(\dfrac{x^2-1}{x(x^2-2)}\)&
 \(\dfrac{(x-3)(x-1)}{x^3-5x^2+6x-1}\)\\
\(\PP{4}\)& \(\dfrac{x(x^2-2)}{x^4-3x^2+1}\)&
 \(\dfrac{(x-2)(x^2-4x+2)}{(x-1)(x^3-6x^2+9x-1)}\)\\
\(\PP{5}\)& \(\dfrac{x^4-3x^2+1}{x(x^2-1)(x^2-3)}\)&
 \(\dfrac{(x^2-5x+5)(x^2-3x+1)}{x^5-9x^4+28x^3-35x^2+15x-1}\)\\
\(\TT\)& \(\dfrac{2}{x-1}\)& \(\dfrac{2}{x-1}\)\\
\(\CCfour\)& \(\dfrac{2x}{x^2-2}\)& \(\dfrac{2(x-3)}{x^2-4x+2}\)\\
\(\CCfive\)& \(\dfrac{2(x-1)}{x^2-x-1}\)& \(\dfrac{2(x-2)}{x^2-3x+1}\)\\
\(\BB\)& \(\dfrac{x-1}{(x-2)(x+1)}\)& \(\dfrac{x-3}{x^2-4x+1}\)\\
\bottomrule
\end{tabular}
\caption{Responses of the eight subcritical branches and the singly marked triangle.}
\label{tab:responses}
\end{table}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Branch & Adjacency factor & Grounded Laplacian factor\\
\midrule
\(\PP{1},\ldots,\PP{5}\)& \(1\)& \(1\)\\
\(\TT\)& \(x+1\)& \(x-3\)\\
\(\CCfour\)& \(x\)& \(x-2\)\\
\(\CCfive\)& \(x^2+x-1\)& \(x^2-5x+5\)\\
\(\BB\)& \(x+1\)& \(x-3\)\\
Center-marked \(P_3\)& \(x\)& \(x-1\)\\
Both-end-marked \(P_5\)& \(x^2-1\)& \((x-3)(x-1)\)\\
\bottomrule
\end{tabular}
\caption{Uncoupled factors within individual branches. Shared poles can produce further uncoupled modes in the sum.}
\label{tab:hidden}
\end{table}

\begin{table}[htbp]\centering\small
\renewcommand{\arraystretch}{1.9}
\begin{tabular}{@{}lll@{}}
\toprule
Branch & \(r_B(x)\) & \(\psi_B(x)\)\\
\midrule
Center-marked \(P_3\)& \(\dfrac{x}{x^2-2}\)&
 \(\dfrac{x-3}{x^2-4x+1}\)\\
Both-end-marked \(P_5\)& \(\dfrac{2(x^2-2)}{x(x^2-3)}\)&
 \(\dfrac{2(x^2-5x+5)}{(x-2)(x^2-4x+1)}\)\\
\bottomrule
\end{tabular}
\caption{Responses of the two critical paths used in the endpoint classification.}
\label{tab:critical}
\end{table}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Old & New & \(\Delta r>0\) on & \(-\Delta\psi\)\\
\midrule
\(\PP{5}\)&\(\TT\)& \((q_A,2)\)& \(>0\) on \((\rho_5,C)\)\\
\(\CCfour\)&\(2\TT\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\(2\CCfive\)&\(2\TT+\PP{1}\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\(\CCfive+\PP{1}\)&\(\TT+\PP{2}\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\(\CCfive+\PP{2}\)&\(\TT+\PP{3}\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\(\CCfive+\PP{3}\)&\(2\TT\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\(\CCfive+\PP{4}\)&\(2\TT\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\(2\PP{1}\)&\(\TT\)& \((q_A,2)\)& \(0\) identically\\
\(\PP{i}+\PP{j}\), \(1\le i\le j\le4,\ (i,j)\ne(1,1)\)&
 \(\TT\)& \((q_A,2)\)& \(>0\) on \((q_L,C)\)\\
\bottomrule
\end{tabular}
\caption{The seventeen dominance rules. Differences use new minus old. The last row comprises nine rules.}
\label{tab:rules}
\end{table}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Old changed branches & New changed branches & Interval for \(\Delta\psi>0\)\\
\midrule
\(\TT\)&\(\CCfive\)&\((q_L,C)\)\\
\(\CCfive\)&\(\TT+\PP{1}\)&\((q_L,C)\)\\
\(\PP{1}\)&\(\PP{2}\)&\((q_L,C)\)\\
\(\PP{2}\)&\(\PP{3}\)&\((q_L,C)\)\\
\(\PP{3}\)&\(\PP{4}\)&\((q_L,C)\)\\
\(\PP{4}\)&\(\TT\)&\((q_*,C)\)\\
\bottomrule
\end{tabular}
\caption{Consecutive representatives. For each row \(\Delta r>0\) on \((q_A,2)\).}
\label{tab:ordered}
\end{table}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Comparison & Positive difference of adjacency responses\\
\midrule
Level 1, one inverse replacement & \(2r_{\TT}-r_{\CCfive}-2r_{\PP{1}}\)\\
Level 2, one inverse replacement & \(r_{\CCfive}-3r_{\PP{1}}\)\\
Level 3, one inverse replacement & \(r_{\TT}-r_{\PP{1}}-r_{\PP{2}}\)\\
Level 4, one inverse replacement & \(r_{\TT}+r_{\PP{2}}-2r_{\PP{1}}-r_{\PP{3}}\)\\
Level 5, one inverse replacement & \(r_{\TT}+r_{\PP{3}}-2r_{\PP{1}}-r_{\PP{4}}\)\\
Level 6, two inverse replacements & \(r_{\TT}+r_{\PP{4}}-4r_{\PP{1}}\)\\
Level 6, one inverse vs.\ preceding & \(2r_{\PP{1}}-r_{\PP{4}}\)\\
Level 6, representative vs.\ one inverse & \(r_{\TT}-2r_{\PP{1}}\)\\
\bottomrule
\end{tabular}
\caption{Equality-range differences on \((q_A,2)\). In the first six rows the preceding level has the larger response. The last two rows use the indicated larger graph.}
\label{tab:ties}
\end{table}

For Tables~\ref{tab:rules}--\ref{tab:ties}, the two strict
sign tests are root freedom of the reduced numerator and
denominator over the indicated interval and positivity at
\(x=199/100\) for adjacency or \(x=37/10\) for the Laplacian.
The exception at the moving pole is treated in the proof of
Lemma~\ref{lem:rules}. Thus Table~\ref{tab:ordered}, for example,
certifies the last comparison for every \(k\ge4\) after the single
lower bound on \(b(G_4+\PP{4})\).

\clearpage
\section{Spectral plots and graph constructions}\label{sec:figures}

\SpectralPlots
\GraphFigures
\clearpage


\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}